\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,xcolor}
\usepackage[letterpaper,textwidth=6.24in,textheight=8.97in,headheight=14pt,headsep=17pt,footskip=28pt,top=1.06in]{geometry}
\definecolor{ink}{HTML}{114765}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Li},pdftitle={Borel equidecomposition and the absorption of null sets},
 pdfsubject={Descriptive set theory and geometric measure theory},pdfkeywords={Borel equidecomposition, measurable matching, spectral gap, invariant measures}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\calC}{\mathcal C}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\TV}{\mathrm{TV}}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\usepackage{booktabs}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace,fancyhdr}
\newcommand{\proofsrc}{https://github.com/VictorLiwentao/borel-equidecomposition/blob/9bc2024af36f98ae0a11a8f547b7bdf17e768401}
\newcommand{\leandecl}[2]{\href{\proofsrc/Solution.lean\#L#1}{\texttt{#2}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Borel equidecomposition\\[3pt]and the absorption of null sets\par}
\vspace{10pt}
{\large Wentao Li\par}
\vspace{5pt}
{\small First draft December 25, 2026 \enspace$\cdot$\enspace Revised December 27, 2026\par}
\end{center}
\vspace{3pt}
\begin{abstract}
\noindent
In every dimension $d\ge 3$, two bounded Borel sets with nonempty
interior and equal Lebesgue measure admit a finite Borel
equidecomposition by orientation-preserving isometries. No regularity
of the boundaries is required. A common outer radius and a positive
lower bound on the inradii suffice to fix the list of allowed motions
in advance. A matching defined almost everywhere can leave uncountably
many points unmatched on just one side. We repair it by moving the
exceptional points into an arbitrarily small ball. The key is to
convert a bounded Borel flow into an injection while controlling the
length of the words in the generators. The number of copies we can
compress then grows exponentially with the number of rounds, while
the number of grid cells needed to record their positions grows only
polynomially. We also prove a classification under a finite covering
condition for five geometric actions. The Euclidean results are formalized in Lean 4.
\end{abstract}
\medskip
\section{Introduction}\label{sec:intro}

\subsection{The Euclidean problem}\label{sec:euclidean}
Suppose a finite list of rigid motions matches two sets point for
point except on a set of measure zero. Can one rearrange the matching
on a null set to include every point, keeping the pieces Borel and
using only finitely many additional motions?

Let $A$ and $B$ be Borel subsets of $\R^d$. A \emph{Borel
equidecomposition} of $A$ and $B$ consists of a finite partition of $A$
into Borel sets $A_1,\ldots,A_n$ and motions $g_1,\ldots,g_n$ such that
\[
                   B=\bigsqcup_{i=1}^n g_i A_i .
\]
Here a motion has the form $x\mapsto Ux+b$, where $U\in\SO(d)$ and
$b\in\R^d$. Such a decomposition preserves Lebesgue measure. Grabowski,
M\'ath\'e and Pikhurko \cite[\S9]{GMP} asked whether equality of measure
suffices for bounded sets with interior in dimension at least three.
Marks \cite[\S4]{Marks} records the question in dimension three.

\begin{theorem}[Euclidean equidecomposition]\label{euclidean}
Let $d\ge3$. Any two bounded Borel subsets of $\R^d$ with nonempty
interior and equal Lebesgue measure admit a Borel equidecomposition.
If both sets lie in $\overline B(0,R)$ and each contains an open ball
of radius $\rho>0$, the motions can be chosen from a finite set
depending only on $d,R,\rho$.
\end{theorem}

\noindent\textbf{Previous work.}
For sets with sufficiently small boundaries, translations already
suffice. Grabowski, M\'ath\'e and Pikhurko \cite{GMPCircle} obtained
measurable pieces in the circle-squaring problem. For bounded Borel
sets of equal positive measure whose boundaries have
upper Minkowski dimension less than $d$, Marks and Unger
\cite[Theorem~1.2]{MU} obtained a Borel equidecomposition by translations
alone. Their theorem applies, for example, to a ball and a cube of equal
volume. Theorem~\ref{euclidean} allows rotations and imposes no condition
on the boundaries. The restriction on the dimension matters. Laczkovich
\cite[Theorem~3]{Lac} constructed planar Jordan domains of equal area
which are inequidecomposable even with arbitrary pieces.

Under the hypotheses of Theorem~\ref{euclidean}, Grabowski, M\'ath\'e
and Pikhurko \cite[Theorem~1.2]{GMP} obtained an equidecomposition with
Lebesgue measurable pieces. Taking a conull Borel subset of each piece
gives a Borel bijection between conull subsets of $A$ and $B$ using the
same motions. The two remainders can have different cardinalities. In that case
any repair of this matching must change some of the matched pairs.

\smallskip
\noindent\textbf{An example.}
Let $A=[0,1)^d$, $Q=[0,\tfrac12)^d$ and
$N=\{x\in Q:x_1\in\mathbb Q\}$. Put $B=A\setminus N$. Both sets have
interior, and $\partial B$ contains $Q$. The identity on $B$ leaves
uncountably many points of $A$ unmatched and misses no point of $B$.
One can repair this matching with just three translations,
counting the identity.
On $Q$ let $R$ add an irrational $\alpha\in(0,\tfrac12)$ to the first
coordinate modulo $\tfrac12$. The sets $R^nN$, $n\ge0$, are pairwise
disjoint. Hence for $Z=\bigcup_{n\ge0}R^nN$ we have $RZ=Z\setminus N$.
Use $R$ on $Z$ and the identity on $A\setminus Z$. The countable union defines
a Borel set, while $R$ acts on it by just two translations.

\subsection{Five geometric actions}\label{sec:actions}
We consider the actions $G\curvearrowright X$ of
\cite[Example~1.9]{GMP}, with $m$ the usual volume measure on $X$.
A \emph{piecewise motion} is a map defined on a Borel set by elements
of $G$ on the members of a finite Borel partition. A bijective piecewise
motion from $A$ onto $B$ is equivalent to a Borel equidecomposition.
Every motion is a homeomorphism, so the images of the pieces are Borel.

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
& Space $X$ & Allowed group $G$ & Dimension\\
\midrule
(i)& $\R^d$ & orientation-preserving isometries & $d\ge3$\\
(ii)& $\mathbb S^d$ & $\SO(d+1)$ & $d\ge2$\\
(iii)& $\R^2$ & $\R^2\rtimes\SL_2(\Z)$ & $2$\\
(iv)& $\R^2\setminus\{0\}$ & $\SL_2(\R)$ & $2$\\
(v)& $\mathbb H^d$ & orientation-preserving isometries & $d\ge2$\\
\bottomrule
\end{tabular}
\end{center}
In (iii) a motion is $x\mapsto Ax+v$ with $A\in\SL_2(\Z)$ and any
$v\in\R^2$. In (iv) the maps are linear and compact closure requires
the set to be bounded away from the origin.

Write $TA=\bigcup_{t\in T}tA$ for $T\subseteq G$ finite. Following
\cite{GMP}, let $\calC$ be the class of sets $A\subseteq X$ with compact
closure for which some $TA$ contains a nonempty open set. A set in
$\calC$ can have empty interior. For instance, let $E=\{x\in[0,1)^d:x_1\notin\mathbb Q\}$.
For any irrational $0<a<1$, the union $E\cup(E+ae_1)$ contains the
open box $(a,1)\times(0,1)^{d-1}$.

\begin{main}[Classification]\label{main}
For any of the actions \textup{(i)--(v)}, let $A\in\calC$ be Borel
and let $B\subseteq X$ be Borel. Then $A$ and $B$ are Borel
equidecomposable if and only if $B\in\calC$ and $m(A)=m(B)$.
\end{main}

Grabowski, M\'ath\'e and Pikhurko \cite[Corollary~1.12]{GMP} proved the
measurable version. The covering condition excludes a genuine obstruction. Koide
\cite{Koide} constructs compact nowhere dense sets of positive measure
that are equidecomposable by translations with arbitrary pieces but
admit no measurable replacement, even by invertible affine maps.
A finite union of images of a compact nowhere dense set under
homeomorphisms has empty interior. Neither member of such a pair
belongs to $\calC$.

The covering condition is preserved by equidecomposition. Indeed, if $A$ is a finite union of pieces moved
into $B$, then $A$ is covered by finitely many translates of $B$.
Moreover, once finitely many translates of $A$ cover a nonempty open
set, finitely many cover any prescribed compact set, by transitivity
and compactness. This observation suggests the following uniform form.

\begin{main}[Uniform list of motions]\label{uniform}
For any of the actions \textup{(i)--(v)}, fix a compact set
$P\subseteq X$ with nonempty interior and a finite set $T\subseteq G$.
There exists a finite set $W\subseteq G$ such that every pair of Borel
sets $A,B\subseteq P$ satisfying
\[
                 P\subseteq TA\cap TB,\qquad m(A)=m(B)
\]
admits a Borel equidecomposition using motions in $W$. In particular,
one such $W$ works for all equal-volume Borel subsets of $P$ each
containing an open ball of a prescribed radius $\rho>0$.
\end{main}

Pieces moved by the same element may be joined, so $|W|$ also bounds
the number of pieces. The partition may depend on the pair. In case
\textup{(i)}, a bounded set with interior belongs to $\calC$ by taking
the identity in the definition. Thus Theorem~\ref{euclidean} follows
from Theorems~\ref{main} and~\ref{uniform} with $P=\overline B(0,R)$
for the uniform assertion.

\subsection{Outline of the proof}
The example in Section~\ref{sec:euclidean} used disjoint translates
modulo a cube. In general even a null set can meet every translate of
itself, as the union of two nonparallel hyperplanes shows. We will
move different parts of the null set by different motions.

\smallskip
\noindent\textbf{Absorption.}
Fix a compact region $P$ and a nonempty open set $U$. We find a finite
set of motions $F$ with the following property. For every Borel null
set $Y$ invariant under $F$, there is an injective piecewise motion
\begin{equation}\label{outline:injection}
                   P\cap Y\longrightarrow U\cap Y
\end{equation}
using $F$. The order of these choices lets us take $Y$ to be the
union of the orbits of the two unmatched sets under the countable group
generated by the matching motions and the motions needed for
\eqref{outline:injection}. Outside $Y$ the original matching stays
intact. Choosing a ball in each target and including both lists of motions
in the group gives injections in both directions on $Y$. The Borel Schr\"oder--Bernstein
argument completes the matching. Section~\ref{sec:match} carries this
out under the weaker covering hypothesis of Theorem~\ref{uniform}.

\smallskip
\noindent\textbf{From a flow to an injection.}
The starting point for \eqref{outline:injection} is Slutsky's proof
of the Borel Ruziewicz theorem \cite{Slutsky}. For a suitable finite
set of rotations about two centres, one can put a bounded Borel flow
on the edges $x\to gx$ of the orbit graph of $Y$ with outgoing flow
exceeding incoming flow by at least one at every vertex. Multiply by
a fixed integer and round down. If the resulting outgoing flow is at
most $C$, place $C+1$ labels at each vertex, send one label along
each unit of flow and leave the others in place. At most $C$ labels
end at any vertex. In particular, writing $[j]=\{1,\ldots,j\}$, we
can inject $Y\times[C+1]$ into $Y\times[C]$ by moving each point at
most one edge. Section~\ref{sec:flow} gives a local version in which
the divergence condition is needed only on a compact set.

\smallskip
\noindent\textbf{Removing the labels.}
A labelled injection can send two points to the same spatial position.
To keep them distinct after removing the labels we must also control
where the points end up. Pairing blocks of $C$ labels and applying the
preceding operation $C$ times to each pair halves the number of blocks.
After $k$ rounds, $2^k C$ labels have become $C$, at a cost of at most
$kC$ edges per point. For rotations about two fixed centres, a point
of the unit cube can then lie in only $O_d((1+k)^d)$ grid cubes.
Translate the output back to the unit cube and record its grid index.
For $k$ large the total number of output labels is still less than
$2^k C$. Iteration now fits arbitrarily many copies into a fixed number
of copies. At a sufficiently fine scale we can place those copies in
disjoint cubes in $U$. This proves \eqref{outline:injection} and
completes the Euclidean argument in Section~\ref{sec:centres}.

\smallskip
\noindent\textbf{The other actions.}
For the sphere, hyperbolic space and the punctured plane we work in
a ball of radius $r$. If the final $C$ copies lie in a ball of radius
$\rho$ with $C\rho\to0$, they fit along a short segment inside $U$.
Section~\ref{sec:packing} proves this criterion. In dimensions at least
three the gap stays bounded below as the distance between the centres
tends to zero. In dimension two the stabilizer of a point on the
sphere or hyperbolic plane is a circle, so the same spectral gap
argument is unavailable. Section~\ref{sec:gap} obtains small motions
by applying the restricted spectral gap theorem of Boutonnet, Ioana
and Salehi Golsefidy \cite{BISG}. For the affine plane we work on
a torus and use relative property~\textup{(T)} in
Section~\ref{sec:torus}.

\section{From conull matchings to Borel equidecompositions}\label{sec:match}

We reduce both main theorems to a statement about null sets. For a
finite set $F\subseteq G$, call $Y$ \emph{$F$-invariant} if $gY=Y$
for all $g\in F$.

\begin{lemma}[Absorption]\label{absorb}
For each of the five actions, let $P\subseteq X$ be compact and
$U\subseteq X$ nonempty and open. There is a finite $F\subseteq G$
such that for every $F$-invariant Borel null set $Y$ there is an
injective piecewise motion
\[
                     P\cap Y\longrightarrow U\cap Y
\]
using only elements of $F$.
\end{lemma}

We prove the lemma in Sections~\ref{sec:centres}--\ref{sec:torus}.
For a null set without any invariance property we may pass to its
saturation, as in the following application.

\begin{corollary}[Spherical caps]\label{cap}
For every nonempty open cap $U\subseteq\mathbb S^2$ there is a finite
list of rotations such that any Borel set of area zero on the sphere
can be cut into Borel pieces and moved disjointly into $U$ by
rotations on the list.
\end{corollary}
\begin{proof}
Take $P=\mathbb S^2$. Enlarge the given null set to the union
of its translates by the countable group $\langle F\rangle$.
Apply Lemma~\ref{absorb} and restrict to the original set.
\end{proof}

\subsection{The repair step}
A \emph{conull partial matching} between $A$ and $B$ is a bijective
piecewise motion $h:A_0\to B_0$ between conull Borel subsets of $A$
and $B$. To repair $h$ when the two sets have interior, we can absorb
the exceptional sets directly into balls inside the targets. For the
larger class $\calC$ we need an intermediate step. We first find a
ball that maps injectively into each target by a piecewise motion.

\begin{proposition}[Repair]\label{repair}
Assume Lemma~\ref{absorb} for the given action. Fix $P,T$ as in
Theorem~\ref{uniform} and a finite set $W_0\subseteq G$. If
$A,B\subseteq P$ are Borel, $P\subseteq TA\cap TB$, and a conull
partial matching uses $W_0$, it extends after changes on null sets
to an exact Borel equidecomposition. The enlarged list of motions
depends only on $P,T,W_0$.
\end{proposition}

\begin{proof}
For distinct $s,t\in T$ the coincidence set
$\{x:s^{-1}x=t^{-1}x\}$ is closed and has empty interior. Indeed,
an isometry of a connected Riemannian manifold is determined by its
restriction to any nonempty open set, and the same uniqueness holds
for affine maps. Choose a point in the interior of $P$ outside these
finitely many closed sets. A sufficiently small open ball $U$ about
this point lies in $P$ and has pairwise disjoint images $t^{-1}U$,
$t\in T$.

Order $T$ once and for all. To send $x\in U$ into $B$ use the first
$t^{-1}$ for which $t^{-1}x\in B$. Existence follows from $P\subseteq TB$.
The rule is Borel and injective since each branch is injective and
distinct branches have disjoint images. The same construction sends
$U$ into $A$. In particular, both injections use a list determined by
the covering hypothesis alone.

Let $F$ be the list for $P,U$ in Lemma~\ref{absorb}. For the given
$h:A_0\to B_0$ put $\Gamma=\langle W_0\cup T\cup F\rangle$ and
\[
 Y=\bigcup_{\gamma\in\Gamma}\gamma\big((A\setminus A_0)
                               \cup (B\setminus B_0)\big).
\]
The group $\Gamma$ is countable and preserves $m$, so $Y$ is a Borel
null set. It contains both defects. On its domain, $h$ preserves
membership in $Y$ in both directions, since it acts pointwise by
elements of $\Gamma$. Thus $h$ maps $A\setminus Y$ bijectively onto
$B\setminus Y$.

Put $E=A\cap Y$ and $H=B\cap Y$. Lemma~\ref{absorb} followed by the
injections just constructed gives
\[
 E\ \lhook\joinrel\longrightarrow\ U\cap Y\
   \lhook\joinrel\longrightarrow\ H,\qquad
 H\ \lhook\joinrel\longrightarrow\ U\cap Y\
   \lhook\joinrel\longrightarrow\ E .
\]
In each chain the first arrow uses $F$, the second $T^{-1}$.
Write $i:E\to H$ and $j:H\to E$ for the composites.

Apply Schr\"oder--Bernstein to $i$ and $j$. Explicitly, set
\[
 Z=\bigcup_{n\ge0}(j\circ i)^n(E\setminus j(H)),\qquad
 f(x)=\begin{cases}
 i(x) & x\in Z,\\
 j^{-1}(x)&x\in E\setminus Z,\\
 h(x)&x\in A\setminus Y .
 \end{cases}
\]
The set $Z$ is Borel because piecewise motions take Borel sets to
Borel sets. The identity $Z=(E\setminus j(H))\sqcup j(i(Z))$ shows
that $j$ takes $H\setminus i(Z)$ bijectively onto $E\setminus Z$,
so $f$ is a bijection onto $B$. The unbounded iteration enters only
in the definition of $Z$. At any point $f$ uses one motion from
\[
                    W=W_0\cup T^{-1}F\cup F^{-1}T. \qedhere
\]
\end{proof}

For Theorem~\ref{main} alone, \cite[Corollary~1.12]{GMP} supplies
a measurable equidecomposition. Restrict each piece to a conull Borel
subset of it. The resulting partial matching is Borel, and the omitted
points on each side form a Borel null set. Proposition~\ref{repair}
then applies with the compact set and the finite cover constructed
below. To prove Theorem~\ref{uniform} we need more control over $W_0$.

\subsection{The uniform conull matching}
\begin{proof}[Proof of Theorem~\ref{uniform} assuming Lemma~\ref{absorb}]
Enlarge $T$ to include the identity and put $q=|T|$. Then
$m(B)=m(A)\ge m(P)/q$. Fix $0<\theta<1/(2q)$.
Since $P\in\calC$, it is a domain of expansion by
\cite[Theorem~1.11]{GMP}.
Thus some finite $R\subseteq G$ has
\[
 m(P\cap RE)\ge\min\big\{(1-\theta)m(P),\,m(E)/\theta\big\}
                       \qquad(E\subseteq P\text{ Borel}).
\]
Let $W_0=T^{-1}R\cup R^{-1}T$. On disjoint copies of $A$ and $B$
join $x\in A$ to $y\in B$ if $y\in W_0x$. Symmetry of $W_0$ means
that the same rule applies with the roles of the two sides reversed.
For a Borel subset $E$ of either side let $N(E)$ be its set of
neighbours. We claim that
\begin{equation}\label{eq:neighbours}
        m(N(E))\ge 2m(E)\qquad\text{or}\qquad m(N(E))>m(A)/2 .
\end{equation}
It suffices to take $E\subseteq A$. If $m(P\cap RE)\ge m(E)/\theta$,
some $tB$, $t\in T$, meets $P\cap RE$ in measure at least
$m(E)/(q\theta)$. Applying $t^{-1}$ puts this intersection in $N(E)$,
which gives the first alternative. Otherwise
$m(P\setminus RE)\le\theta m(P)<m(B)/2$. Since $1\in T$, the set
$W_0$ contains $R$. Hence $N(E)$ contains $B\cap RE$ and we have the
second alternative.

Condition~\eqref{eq:neighbours} is the bipartite expansion condition
of \cite[(2.5)]{GMP} with $c=1$. The graph is Borel and locally finite.
It is contained in the orbit relation of the action on
$X\times\{0,1\}$ generated by $W_0$ acting on the first coordinate
and the transposition of the two layers. This Polish space carries the
sum of the two copies of $m$, a $\sigma$-finite invariant measure of
full support. The two sides have equal positive finite measure.
The matching theorem of Lyons and Nazarov \cite[Remark~2.6]{LN},
in the form of \cite[Theorem~3.3]{GMP}, now gives an almost-everywhere
perfect Borel matching. Choosing the first witnessing motion in $W_0$
for each matched pair gives a conull partial matching. Its list
depends only on $P,T$, as required for Proposition~\ref{repair}.

For the assertion about balls, it remains to choose a single covering
family for every possible centre. The open sets
$\{(x,y)\in P^2:D(t^{-1}y,x)<\rho\}$ for $t\in G$ cover $P^2$
by transitivity, where $D$ is the metric of $X$. A finite subcover
gives a set $T$ with $P\subseteq T B(x,\rho)$ for every $x\in P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{uniform}]
A piecewise bijection preserves volume. Also $B$ is covered by finitely
many translates of $A$, so its closure is compact. The inverse maps
show that finitely many translates of $B$ cover $A$, proving $B\in\calC$.

Conversely, suppose both sets belong to $\calC$ and have equal volume.
Fix a compact neighbourhood $P$ of $\overline{A\cup B}$. By definition,
$T_A A$ contains some nonempty open $U_A$ for a finite $T_A\subseteq G$.
Transitivity implies that the translates of $U_A$ cover $P$, and
compactness gives a finite subcover. Composing its motions with $T_A$
gives a finite family whose images of $A$ cover $P$. Repeat for $B$
and take the union of the two families as $T$ in Theorem~\ref{uniform}.
\end{proof}

\subsection{Invariant charges}
\begin{corollary}\label{charges}
For each action in the table, every nonnegative finite-valued
$G$-invariant finitely additive measure on the ring of relatively
compact Borel sets is a constant multiple of $m$.
\end{corollary}
For (i) and (ii) this recovers the conclusion of Slutsky's Borel Ruziewicz theorem
\cite[Theorems A and B]{Slutsky}. Compare \cite[Theorem~1.14]{GMP}
for charges defined on a larger ring.
\begin{proof}[Proof of Corollary~\ref{charges}]
Let $\lambda$ be such a measure. Choose two disjoint relatively
compact open balls. For some $a>0$ each contains open balls of
every volume $0<t<a$. By Theorem~\ref{main} the value of $\lambda$
on any relatively compact Borel set of volume $t$ with nonempty interior
depends only on $t$.
Call this value $l(t)$. Taking disjoint balls of volumes $s,t$
shows $l(s+t)=l(s)+l(t)$ for $s,t>0$, $s+t<a$. Since $l$ is nonnegative it is nondecreasing. Fixing $t_0\in(0,a)$,
additivity first gives $l(t)=ct$ for rational multiples $t$ of $t_0$
in $(0,a)$, with $c=l(t_0)/t_0$, and then for all $t$ by monotonicity.

Partition an arbitrary relatively compact Borel set into finitely
many Borel sets each contained in a ball of volume less than $a/2$
whose closure misses an open ball. Such a cover exists by compactness.
For each part $E$ adjoin an open ball $D$ of volume less than $a/2$
disjoint from $E$. Subtracting $\lambda(D)$ from $\lambda(E\cup D)$
gives $\lambda(E)=c m(E)$. Add over the partition.
\end{proof}

\section{A local Borel flow and its integer form}\label{sec:flow}

We turn a lower bound on the displacement of singular probabilities
into an injection between labelled copies of a null set. Two features
of the estimates will be used later. The bound on the number of labels
is independent of the compact region on which we work, provided the
displacement gap is fixed. The distance in the orbit graph travelled
by any one point grows only linearly with the number of halvings.

Let $X$ be a locally compact second countable metric space with a Radon
measure $m$. Fix a nonempty finite symmetric set $S$ of $m$-preserving
homeomorphisms, write $s=|S|$ and let $S^{\le j}$ consist of all words
of length at most $j$, including the identity. Invariance in this section
means $S$-invariance. We use $\|\lambda\|_{\TV}=|\lambda|(X)$, so
mutually singular probability measures are at distance two.

\subsection{Pointwise divergence}
For a field $H=(H_g)_{g\in S}$ of functions on $X$, interpret $H_g(x)$
as the amount sent along the directed edge $x\to gx$. The net outflow
at $x$ is
\[
  \operatorname{div} H(x)=\sum_{g\in S}
            \big(H_g(x)-H_g(g^{-1}x)\big).
\]
The distinction between the two arguments on the right is important.
In the next lemma the lower bound on the divergence is local, but the
field is defined on all of $X$ because incoming edges can start outside
the compact set.

\begin{lemma}[Local divergence]\label{local}
Let $K\subseteq X$ be compact and $0<\eta\le 2$. Suppose
\begin{equation}\label{sing}
  \max_{g\in S}\|g_*\nu-\nu\|_{\TV}\ge\eta
\end{equation}
for every Borel probability $\nu\perp m$ supported on $K$.
For any invariant Borel null set $Y$ there is a Borel field $H$
vanishing off $Y$ with
\[
 0\le H_g\le 8/\eta,\qquad
 \operatorname{div}H(x)\ge 1\quad(x\in K\cap Y).
\]
\end{lemma}

\begin{proof}
We adapt Slutsky's continuous-field and threshold arguments
\cite[Lemma~3.2 and \S4]{Slutsky}. On a compact null set the assertion
follows from separation. The difficulty is that $K\cap Y$ need not be
a countable union of compact null sets. Moreover, if we choose different
continuous fields at adjacent points, the incoming terms in the
divergence can change. We shall choose fields using a common threshold
$t\in[0,1)$, so that adjacent points use the same field except on a
set of thresholds of small measure.

\smallskip\noindent\emph{Continuous fields for compact null sets.}
Set $M=4/\eta$. Call a compact set $E\subseteq K$ admissible if a
continuous field $c$ on $X$ with $0\le c_g\le M$ has
$\operatorname{div} c>1$ on $E$. We claim that every compact null $E$ is admissible.

For $E\ne\varnothing$ consider in $C(E,\R)$ the restrictions of
divergences of continuous bounded real fields $b$ with
$\sum_g\|b_g\|_\infty<2/\eta$. If this convex set misses the open
convex set of functions strictly above one, separation gives a nonzero
continuous functional bounded above on the former by its infimum on
the latter. The separating functional is positive, since adding a
nonnegative function to a function strictly above one preserves that
property. Normalize the functional to a probability
$\nu$ on $E$ by the Riesz representation theorem. Then
$\int\operatorname{div} b\,d\nu\le1$. A field whose only nonzero
component is $b_g$ pairs with $\nu$ by
\[
 \int \operatorname{div} b\,d\nu
     =\int b_g\,d\big(\nu-(g^{-1})_*\nu\big).
\]
Testing this component and its negative gives
$\|\nu-(g^{-1})_*\nu\|_{\TV}\le\eta/2$ for each $g$, since continuous
tests on $E\cup g^{-1}E$ extend to $X$ with the same bound. This
contradicts \eqref{sing}. Thus some such $b$ works. Adding the constant
$\|b_g\|_\infty$ to each component leaves divergence unchanged and
gives $c$.

\smallskip\noindent\emph{Compact covers with slowly varying cutoffs.}
The covers below will be used through intersections. Each point
of $Z=K\cap Y$ must occur infinitely often, and intersecting the
successive sets that contain it must eventually give a null set in
the limit. At the same time we need membership to vary slowly along
edges. Choose positive integers $L_j$ for $j\ge1$ so that
$Ms\sum_j L_j^{-1}\le 1/2$. We can choose compact
$D_j\subseteq K$ such that every point of $Z$ belongs to infinitely
many $D_j$ and
\[
 m(D_j)\le a_j:=2^{-j}/|S^{\le L_j}|.
\]
To see this, partition the indices into countably many infinite lists. On each list $j_1,j_2,\ldots$, choose a relatively open
$U\subseteq K$ containing $Z$ of measure less than $a_{j_1}$.
Let $u$ be a continuous nonnegative function on $K$ positive exactly
on $U$. Pick $t_\ell\downarrow0$ strictly positive with
$m(\{0<u\le t_\ell\})<a_{j_{\ell+1}}$ by continuity from above.
Take $\{u\ge t_1\}$ and then the closed bands
$\{t_{\ell+1}\le u\le t_\ell\}$ in succession. Each list covers $Z$.

Define compact $E_j=S^{\le L_j}D_j$ and Borel functions
\[
 \phi_j(x)=\frac1{L_j}\sum_{h=0}^{L_j-1}
                         \mathbf 1_{S^{\le h}D_j}(x).
\]
Then $m(E_j)\le2^{-j}$, $\phi_j=1$ on $D_j$ and $\phi_j=0$ off
$E_j$. Distances in word length to $D_j$ change by at most one
across an edge (or remain infinite), so
$|\phi_j(x)-\phi_j(g^{-1}x)|\le 1/L_j$.

\smallskip\noindent\emph{Choosing the fields.}
For each nonempty finite index set $J$ for which
$K\cap\bigcap_{j\in J}E_j$ is admissible, fix one witnessing field
$c^J$. There are only countably many choices to make. Given $x\in Y$
and $0\le t<1$, form the increasing list
\[
                      I(x,t)=\{j:\phi_j(x)>t\}.
\]
Read the list up to the first nonempty initial segment $J$ for which
$c^J$ has been fixed. Write $c^{x,t}=c^J$, taking the zero field if the
search never succeeds. This is a Borel choice from a countable family.
For a specified finite initial segment, the tests involve only the
indices up to its last member.

For $x\in Z$ the search succeeds for every $t<1$. Indeed $x$ belongs
to infinitely many $D_j$ and $\phi_j=1$ there, so $I(x,t)$ is infinite.
As $J$ runs through its initial segments, the compact sets
$K\cap\bigcap_{j\in J}E_j$ decrease to a set containing $x$ of measure
zero, since $m(E_j)\le2^{-j}$. The limiting compact set is admissible.
A continuous witness for it has divergence strictly greater than one
on an open neighbourhood of the set. By compactness this neighbourhood
contains one of the finite intersections. It follows that
$\operatorname{div}c^{x,t}(x)>1$.

\smallskip\noindent\emph{Comparing the incoming terms.}
For $x\in Y$ put $H_g(x)=2\int_0^1 c^{x,t}_g(x)\,dt$, and set $H_g=0$
off $Y$. Bounded Borel integration gives a Borel field with
$0\le H_g\le 2M$. Fix $x\in Z$ and $g\in S$, and put $y=g^{-1}x$.
The point $y$ belongs to $Y$, though it may lie outside $K$. The
incoming term in $\tfrac12\operatorname{div} H(x)$ uses $c^{y,t}_g(y)$,
whereas the preceding divergence estimate uses $c^{x,t}_g(y)$.
For a fixed $j$ the two lists disagree on membership of $j$ only on
an interval of length $|\phi_j(x)-\phi_j(y)|$. When the lists agree,
they select the same entire field. Consequently
\[
 \int_0^1 |c^{x,t}_g(y)-c^{y,t}_g(y)|\,dt
 \le M\sum_j|\phi_j(x)-\phi_j(y)|
 \le M\sum_j L_j^{-1}.
\]
Summing over $g$ now gives
\[
 \tfrac12\operatorname{div} H(x)
 \ge \int_0^1\operatorname{div} c^{x,t}(x)\,dt-Ms\sum_j L_j^{-1}
 \ge \tfrac12 .\qedhere
\]
\end{proof}

\subsection{Integer labels}
The rounding step costs at most one unit per generator. We keep
track of this dependence on $s$ because in Section~\ref{sec:gap}
the number of generators will increase as their displacements decrease.

\begin{lemma}[Compression with a word-length bound]\label{compress}
Under the hypotheses of Lemma~\ref{local}, put
\[
 C=s\left\lceil 8(s+1)/\eta\right\rceil,\qquad [b]=\{1,\ldots,b\}.
\]
Suppose $D\subseteq X$ is Borel, $k\ge 0$ an integer, and
$S^{\le kC}D\subseteq K$. For every invariant Borel null set $Y$
there is a Borel injection
\[
  (D\cap Y)\times [2^k C]\ \longrightarrow\
             (S^{\le kC}D\cap Y)\times[C]
\]
acting on the first coordinate by words of length at most $kC$.
The chosen words can be recorded by a Borel function.
\end{lemma}

\begin{proof}
Take $H$ from Lemma~\ref{local}. Send $f_g(x)=\lfloor (s+1)H_g(x)\rfloor$
integer units on the directed edge from $x$ to $gx$ labelled $g$.
Write $O(x)=\sum_g f_g(x)$ and $I(x)=\sum_g f_g(g^{-1}x)$.
We have $O\le C$ everywhere and $O-I\ge1$ on $K\cap Y$, since the
loss from rounding outgoing edges is at most $s$ and rounding incoming
edges can only help.

We first construct a one-step injection
\[
             E\times[C+1]\longrightarrow S^{\le1}E\times[C]
\]
for every Borel $E\subseteq K\cap Y$ with $S^{\le1}E\subseteq K$.
Order the generators and, at each $x\in E$, send the first $O(x)$
labels along the outgoing edges in that order, one per unit of flow.
The other labels stay at $x$. A destination $y\in S^{\le1}E$ receives
at most
\[
 I(y)+\mathbf 1_E(y)(C+1-O(y))\le I(y)+C+1-O(y)\le C
\]
labels. The last inequality uses the divergence bound at the
\emph{destination}, which is why the hypothesis includes the whole
one-step neighbourhood of $E$.

Assign new labels in order of arrival type. A moving label is specified
at $y$ by a generator $g$ and a unit number on the edge from $g^{-1}y$.
Stationary labels come last, in their original order. All these tests
are Borel, and distinct arrivals have distinct descriptions even in
the presence of loops or coincident images. Their ranks therefore give
the required injection.

For example, suppose $y\in E$ has $O(y)=3$ and $I(y)=2$, with
both incoming units sent from $E$. Sending out three labels leaves
$C-2$ at home. The new ranks are as follows.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Arrival at $y$ & Identifier before ranking & New label\\
\midrule
First moving unit & $(g_1,r_1)$ & $1$\\
Second moving unit & $(g_2,r_2)$ & $2$\\
Stationary units & $4,\ldots,C+1$ & $3,\ldots,C$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Even if $g_1^{-1}y=g_2^{-1}y$, the first two rows remain distinct.
The generator and the unit number recover the departing label at
the source. If a source lies outside $E$, its unit is omitted before
the ranks are assigned.

For $b>C$ apply this operation to the first $C+1$ labels and shift the
remaining labels down by one into the disjoint range $C+1,\ldots,b-1$.
In $C$ steps this reduces $2C$ labels to $C$. Starting with $2^k$
blocks of size $C$, pair the blocks and perform the reduction on all
pairs in parallel, keeping their output ranges disjoint. After $j$
rounds the number of blocks is $2^{k-j}$ and every point lies in
$S^{\le jC}D\cap Y$. Thus $k$ rounds suffice, and every intermediate
step takes place in $K$. Recording the chosen moves requires only
finitely many Borel tests.
\end{proof}

\Needspace{7\baselineskip}
\section{Two centres and the Euclidean proof}\label{sec:centres}

\subsection{A gap independent of the distance between the centres}
Rotations about one centre preserve distance from that centre.
In particular, they fix a singular probability, the point mass at the
centre. With two distinct centres, three successive angular averages
turn every probability into an absolutely continuous one. Slutsky
\cite[Proposition~6.9]{Slutsky} uses this fact in Euclidean space.
We give a common argument for the three spaces of constant curvature.
The uniformity as the centres approach one another will be useful in
Section~\ref{sec:packing}.

\begin{proposition}[Two-centre estimate]\label{prop:centres}
Let $X$ be $\R^d$, $\mathbb S^d$ or $\mathbb H^d$, where $d\ge 3$.
Write $D$ for geodesic distance, $m$ for volume and $o\in X$ for a
base point. There are $L<\infty$ and $\eta>0$, depending only on $d$,
such that for each $0<r<1$ there is a nonempty symmetric set $S_r$
of at most $L$ orientation-preserving isometries with
\begin{equation}\label{eq:centres-gap}
  \max_{s\in S_r}\|s_*\nu-\nu\|_{\TV}\ge\eta
   \qquad\text{for every Borel probability $\nu\perp m$.}
\end{equation}
For every word $w$ of length at most $k$ in $S_r$ and every $x\in X$,
\begin{equation}\label{eq:centres-speed}
  D(o,wx)\le D(o,x)+2kr.
\end{equation}
\end{proposition}

\begin{proof}
Choose $b$ with $D(o,b)=r$. For $a=o,b$ identify the stabilizer of
$a$ in the orientation-preserving isometry group with $\SO(d)$ by
choosing an oriented orthonormal frame at $a$. Write $A_a$ for
averaging a measure over this compact stabilizer using Haar probability.
Thus $A_a\delta_x$ is the uniform probability on the geodesic sphere
of radius $D(a,x)$ about $a$. This includes the point masses at $a$
and, on the round sphere, at its antipode.

By the spherical spectral gap theorem of Margulis, Sullivan and
Drinfeld \cite{Mar,Sul,Dri}, in the form stated in
\cite[Theorem~5.8]{Slutsky}, there exist a finite nonempty
symmetric $Q\subseteq\SO(d)$ and $\kappa>0$ such that, on the unit
tangent sphere with uniform probability $\sigma$,
\[
  \kappa^2\|f-\sigma(f)\|_2^2
       \le \sum_{q\in Q}\|f-f\circ q\|_2^2
       \qquad(f\in L^2(\sigma)).
\]
Write $Q_a$ for its copy fixing $a$, and put $S_r=Q_o\cup Q_b$.
Each generator moves $o$ by at most $2r$, proving
\eqref{eq:centres-speed}.

\smallskip
\noindent\emph{Averaging one centre at a time.}
For every Borel probability $\nu$ on $X$ we have
\begin{equation}\label{eq:one-centre}
  \|\nu-A_a\nu\|_{\TV}
       \le 2\kappa^{-2}\sum_{s\in Q_a}\|\nu-s_*\nu\|_{\TV}.
\end{equation}
Indeed, for $f=\mathbf 1_E$ one has
$\|f-\sigma(f)\|_1=2\|f-\sigma(f)\|_2^2$ and
$\|f-f\circ q\|_2^2=\|f-f\circ q\|_1$.
For a nonnegative integrable $f$, write
$f=\int_0^\infty\mathbf 1_{\{f>t\}}\,dt$. Applying the indicator
inequality at each level and integrating gives
\[
 \|f-\sigma(f)\|_1\le 2\kappa^{-2}\sum_{q\in Q}\|f-f\circ q\|_1,
\]
since the integral of the absolute difference of two superlevel
indicators is the absolute difference of the two values.

Polar coordinates about $a$ then give \eqref{eq:one-centre} for
measures with densities, by integrating the angular inequality in the
radius.

For general $\nu$, replace each point by normalized volume on
the ball of radius $t$ about it. This operation contracts total
variation, commutes with every isometry and converges weakly to the
identity as $t\downarrow0$. It also commutes with $A_a$. Lower
semicontinuity of the total variation norm under weak convergence
proves \eqref{eq:one-centre}.

\smallskip
\noindent\emph{Three averages.}
We claim $A_oA_bA_o\nu\ll m$. The first average $A_o\nu$ gives
zero mass to $b$ and, in the spherical case, to its antipode, since
neither is a singleton orbit of the stabilizer of $o$.
Hence $A_bA_o\nu$ is a mixture of uniform measures on nondegenerate
geodesic spheres about $b$. On one such sphere of radius $t$, put $u=D(o,x)$ and let $\theta$
be the angle at $b$ between the directions to $o$ and to $x$.
Figure~\ref{fig:averages} illustrates the effect of averaging about
$o$ on one component of this mixture.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
  \coordinate (O) at (0,0);
  \coordinate (B) at (1.72,0);
  \coordinate (X) at (1.26,.797);
  \draw[ink,thick] (B) circle (.92);
  \draw (O) -- node[pos=.23,below] {$r$} (B)
            -- node[midway,right] {$t$} (X)
            -- node[midway,above] {$u$} (O);
  \draw (1.42,0) arc[start angle=180,end angle=120,radius=.30];
  \node at (1.195,.255) {$\theta$};
  \fill (O) circle (1.35pt) node[left] {$o$};
  \fill (B) circle (1.35pt) node[below] {$b$};
  \fill (X) circle (1.35pt) node[above left] {$x$};
  \draw[->,semithick] (3.15,0) -- node[above] {$A_o$} (5.10,0);
  \begin{scope}[shift={(8.05,0)},scale=.74]
    \fill[ink!9,even odd rule] (0,0) circle (2.64) (0,0) circle (.80);
    \draw[ink,thick] (0,0) circle (2.64) (0,0) circle (.80);
    \draw[dashed,ink] (0,0) circle (1.491);
    \draw (0,0) -- node[pos=.779,above,sloped,inner sep=1.2pt] {$r+t$} (32:2.64);
    \draw (0,0) -- (130:.80);
    \fill (130:.80) circle (1.4pt);
    \draw[thin] (130:.80) -- (130:2.97) node[above left] {$r-t$};
    \draw (0,0) -- node[pos=.70,right,inner sep=1.2pt] {$u$} (-68:1.491);
    \fill (0,0) circle (1.8pt) node[below left,inner sep=1pt] {$o$};
  \end{scope}
\end{tikzpicture}
\caption{A section through the two centres in the Euclidean case,
with $0<t<r$. A uniform point on the sphere about $b$ has a
continuously distributed radius $u$ about $o$. Averaging about $o$
spreads each such radius over its sphere. The shaded annulus shows the
support of the resulting measure.}
\label{fig:averages}
\end{figure}

For a uniform direction at $b$, $z=\cos\theta$ has density proportional
to $(1-z^2)^{(d-3)/2}$ on $(-1,1)$. The three cosine laws give
\[
\begin{array}{ll}
  u^2=r^2+t^2-2rtz, & X=\R^d,\\
  \cos u=\cos r\cos t+\sin r\sin t\,z, & X=\mathbb S^d,\\
  \cosh u=\cosh r\cosh t-\sinh r\sinh t\,z, & X=\mathbb H^d .
\end{array}
\]
In each line the coefficient of $z$ is nonzero. Thus the function of
$u$ on the left has a density. The radius $u$ itself has a density as
well. Indeed, if $E$ is a null set of radii, its image under the
locally Lipschitz function on the left is null, so $u$ lies in $E$
with probability zero. This argument persists under mixtures. The
last average about $o$ gives uniform conditional angular measure, and
the polar volume density is strictly positive at every interior radius.
This proves $A_oA_bA_o\nu\ll m$.

\smallskip\noindent\emph{Uniformity in the distance.}
We need no estimate on the size of the resulting density. Its absolute
continuity alone gives the same separation for every $r>0$ in the
stated range.

If $\nu\perp m$, it follows that
$\|\nu-A_oA_bA_o\nu\|_{\TV}=2$. Telescoping and using contraction
by each average, we obtain
\[
  2\le 2\|\nu-A_o\nu\|_{\TV}+\|\nu-A_b\nu\|_{\TV}
     \le 6\kappa^{-2}|Q|\max_{s\in S_r}\|\nu-s_*\nu\|_{\TV}.
\]
This proves \eqref{eq:centres-gap} with $\eta=\kappa^2/(3|Q|)$ and
$L=2|Q|$.
\end{proof}

\subsection{Folding the Euclidean grid}\label{sec:grid}

An injection from $C+1$ copies of a set into $C$ copies gives no
immediate prescription for putting two copies into one. The general
question of such an implication for Borel actions is discussed in
\cite[Question~7.7]{BBW}. For Lemma~\ref{absorb} we have the freedom to
choose the scale of the grid. It will suffice to reduce an arbitrary
number of copies of a cube to a fixed number, independent of the scale.

Put $Q=[0,1)^d$ and abbreviate $E\times[t]$ to $tE$ for a positive
integer $t$. Write $tE\preceq qH$ for a Borel injection
$tE\to qH$ whose spatial component uses finitely many motions.
These comparisons compose, and one may take disjoint unions by
recording the index of the summand.

\begin{lemma}[Folding]\label{fold}
For $d\ge3$ there are a finite symmetric set $S$ of direct isometries
and a positive integer $q$ such that, whenever a Borel null set $Y$
is invariant under $S$ and integer translations, $E=Q\cap Y$ satisfies
\[
                       tE\preceq qE\qquad(t=1,2,\ldots).
\]
For fixed $t$ the list of possible motions is independent of $Y$.
\end{lemma}

\begin{proof}
Choose $o=0$ and $r=1/2$ in Proposition~\ref{prop:centres}, and
write $S=S_r$. The constant $C$ in Lemma~\ref{compress} is independent
of the compact region $K$, because \eqref{eq:centres-gap} holds on
the whole space. For each $k\ge1$ take
\[
 K=\overline B(0,\sqrt d+kC),\qquad
 c_k=(2\lceil\sqrt d+kC\rceil+3)^d.
\]
By \eqref{eq:centres-speed}, $S^{\le kC}Q\subseteq K$.
At most $c_k$ integer translates of $Q$ meet $K$, since each coordinate
of a possible cube index lies between $-\lceil\sqrt d+kC\rceil-1$
and $\lceil\sqrt d+kC\rceil+1$. Apply Lemma~\ref{compress} to $D=Q$.
For each output $(y,i)$ write $y=j+z$ with $j\in\Z^d$ and $z\in Q$.
The folding map is
\[
                      (y,i)\longmapsto (z,(j,i)).
\]
The half-open convention makes this representation unique on every
face. Keeping $j$ lets us recover $y$ even if different cubes give
the same $z$. Integer translation invariance gives $z\in E$. Thus
\[
                         (2^k C)E\preceq(c_k C)E .
\]

The two factors on the right have different origins. The flow
leaves $C$ labels at a point, and folding records at most $c_k$ possible
cubes. Discarding the cube index would lose injectivity. Retaining it
costs only polynomial growth in the number of rounds.

Choose $k$ so that $2^k>c_k$, possible because $c_k$ grows at most
polynomially. Set $q=c_k C$. Restricting the source gives
$(q+1)E\preceq qE$. Whenever $t>q$, use this injection on the first
$q+1$ labels, and keep the others in a disjoint output range.
This reduces $t$ by one. Finite iteration proves the claim, since
all words and cube translations at each step range over fixed finite lists.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{absorb} for Euclidean space]
The order of the choices is important. We first fix the output
multiplicity $q$ at unit scale. We then choose a mesh small enough to
fit $q$ cells in the target. Only now will we count the source cells.
Lemma~\ref{fold} allows that count to be arbitrarily large.

Fix the compact source $P$ and nonempty open target $U$. Choose
$h>0$ so small that $U$ contains $q$ disjoint grid cubes $h(j+Q)$
with $j\in\Z^d$. For example, inside a ball of radius $\rho$ take
the cube containing its centre and the next $q-1$ cubes along the
first axis, with $h\sqrt d(q+1)<\rho$. Let $t$ be the number of
grid cubes meeting $P$. The case $t=0$ is immediate.

With $D_h x=hx$, include in $F$ the conjugates $D_h S D_h^{-1}$
and translations by $he_i$ for all standard basis vectors. A
conjugated motion is again a motion, since
\[
           D_h (V\,\cdot+b)D_h^{-1}(x)=Vx+hb .
\]
For an $F$-invariant Borel null set $Y$, apply Lemma~\ref{fold}
to $D_h^{-1}Y$ and conjugate back. With $E_h=Y\cap hQ$ this gives
the middle arrow in
\[
              P\cap Y\ \preceq\ t E_h\ \preceq\ q E_h\
                                     \preceq\ U\cap Y .
\]
The first arrow translates the input to $hQ$ and records the cube.
The last realizes each label in its own grid cube inside $U$.
Both arrows preserve membership in $Y$ by $h\Z^d$-invariance.
Include in $F$ all possible composite motions. This enlarges only
a fixed finite list and proves the lemma.
\end{proof}

All motions in the final list are orientation-preserving isometries.
In particular the dilation was used only to conjugate a finite set of
motions. This proves Lemma~\ref{absorb} in case~\textup{(i)}, and hence
Theorem~\ref{euclidean} by Section~\ref{sec:match}.

\Needspace{7\baselineskip}
\section{Packing the remaining labels}\label{sec:packing}

The proof in Section~\ref{sec:grid} uses the same cube twice. We
fold all the inputs into it, then fold the outputs back into it at the
expense of extra labels. In the other geometries we can omit the second
operation if we can make the region reached by the flow small enough.
The following criterion quantifies the tradeoff. It allows the number of
generators to grow as the permitted displacement decreases.

\begin{proposition}[Packing criterion]\label{pack}
Consider (i), (ii), (iv) or (v), with dimension $d$.
Fix a base point $o$ and a compact neighbourhood $K$ of $o$.
In (iv) take $o=e_1$ and Euclidean distance. Suppose that for
all sufficiently small $r>0$ there is a nonempty finite symmetric
$S_r\subseteq G$ satisfying \eqref{sing} on $K$ with a fixed
$\eta>0$. Suppose also that, for some $b>0$ independent of $r$,
\[
  |S_r|=O(r^{-1/10}),\qquad
  D(o,gx)\le D(o,x)+br\qquad(x\in K,\ g\in S_r),
\]
where $D$ is the distance on $X$. Then Lemma~\ref{absorb} holds.
\end{proposition}

\begin{proof}
Let $P,U$ be as in Lemma~\ref{absorb}. For fixed small $r$, set
$S=S_r$ and write $C$ for the integer in Lemma~\ref{compress},
so that $C=O(r^{-1/5})$. We may assume $0<\eta\le2$.
Let $D_r=\overline B(o,r)$ and $k=\lceil(d+1)\log_2(1/r)\rceil$.
Then
\begin{equation}\label{radius}
 S^{\le kC}D_r\subseteq\overline B(o,\rho)\subseteq K,\qquad
 \rho=r+brkC,\qquad C\rho=O(r^{3/5}\log(1/r))=o(1).
\end{equation}
To check the order of the estimates, first note that
$C\rho=Cr+brkC^2=O(r^{4/5}+r^{3/5}\log(1/r))$. In particular
$\rho\to0$, so the larger ball lies in $K$. Starting in $D_r$, a
word of length $j\le kC$ stays within distance $r+brj$ of $o$ by
induction. Thus every application of the displacement bound takes
place inside the compact set where it is assumed.

We use two elementary geometric facts. First, $P$ is covered by
$O_P(r^{-d})$ images of $D_r$. Second, $C$ pairwise disjoint images
of $\overline B(o,\rho)$ fit inside $U$ for small enough $r$.
For the isometric actions, take a maximal $r$-separated subset of
$P$. Its open balls of radius $r/2$ are disjoint
and have volumes bounded below by a constant times $r^d$. These
balls lie in a fixed compact neighbourhood of $P$, which proves
the covering assertion. For the packing choose $C$ equally spaced
centres on a fixed short geodesic segment inside $U$ with spacings
at least $3\rho$, possible by \eqref{radius}. Transitivity realizes all
these balls as images.

For the punctured plane the maps need not be isometries. What we
need instead is a uniform bound on the distortion on the two compact
sets where the centres are chosen. Write $x^\perp=(-x_2,x_1)$ and set $T_x=[x,x^\perp/|x|^2]\in\SL_2(\R)$, so $T_xo=x$.
For $x$ ranging over $P$ and a compact line segment inside $U$, both
$T_x$ and $T_x^{-1}$ have operator norms bounded by a common $L$.
Thus $T_x D_r$ contains the ball of radius $r/L$ about $x$, and
$T_x\overline B(o,\rho)$ lies in the ball of radius $L\rho$ about $x$.
Use the preceding covering and spacing arguments at these two radii.

Choose $r$ small enough that both geometric conditions hold and the
covering has at most $2^k C$ members, since $2^k\ge r^{-(d+1)}$.
Include in $F$ the covering and packing maps, their inverses, and $S$.
For an $F$-invariant Borel null set $Y$, send each $x\in P\cap Y$
into $D_r\cap Y$ by the inverse of the first covering map whose
image contains $x$. Retain the index as a label. By
Lemma~\ref{compress} and \eqref{radius} we have Borel injections
\[
 P\cap Y\ \lhook\joinrel\longrightarrow\
 (D_r\cap Y)\times[2^k C]\ \lhook\joinrel\longrightarrow\
 (\overline B(o,\rho)\cap Y)\times[C]\
 \lhook\joinrel\longrightarrow\ U\cap Y .
\]
The last arrow uses the packing map specified by the label. The
composite uses only finitely many motions. Include all of them
in $F$, independently of $Y$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{absorb} on $\mathbb S^d$ and $\mathbb H^d$ for $d\ge3$]
Take $S_r$ from Proposition~\ref{prop:centres}. The gap is uniform on
the whole space and the number of generators is bounded independently
of $r$. The estimate \eqref{eq:centres-speed} for words of length one
gives $b=2$, so Proposition~\ref{pack} applies.
\end{proof}

\Needspace{7\baselineskip}
\section{Small motions that displace singular measures}\label{sec:gap}

For the three remaining applications of Proposition~\ref{pack}, we
need motions that are small on a prescribed compact set and yet move
every singular probability there by an amount bounded below independently
of the scale. In addition, their number must grow slowly enough for
the packing estimate \eqref{radius}. We shall obtain all three properties
from a quantitative estimate on the ambient Lie group.

We use the unit sphere, the hyperboloid model of the hyperbolic plane
and the Euclidean metric on the punctured plane. In each case $m$ is
the invariant area measure. The matrix norm $\|\cdot\|_{\mathrm{HS}}$
is the Hilbert--Schmidt norm.

\Needspace{7\baselineskip}
\begin{theorem}[Small motions]\label{thm:gap}
Consider any of the three actions
\[
 (G,X)=(\mathrm{SO}(3),S^2),\qquad
 (\mathrm{SO}^{0}(2,1),\mathbb H^2),\qquad
 (\mathrm{SL}_2(\mathbb R),\mathbb R^2\setminus\{0\}),
\]
where the superscript $0$ indicates the identity component.
Fix a compact set $K\subseteq X$. For every sufficiently small
$\varepsilon>0$ there is a finite nonempty symmetric set $S\subseteq G$ with
\[
 |S|\le 4\varepsilon^{-1/10},\qquad
 \|s-I\|_{\mathrm{HS}}<\varepsilon\quad(s\in S),
\]
such that every Borel probability $\nu$ supported on $K$ and singular
with respect to $m$ satisfies
\begin{equation}\label{eq:gap-singular}
 \max_{s\in S}\|s_*\nu-\nu\|_{\mathrm{TV}}\ge \tfrac14 .
\end{equation}
The displacement of points of $K$ by these motions is
$O_K(\varepsilon)$ in the respective geometric metrics.
\end{theorem}

Taking $\varepsilon=r$ and using the triangle inequality gives the
radial estimate in Proposition~\ref{pack}. Thus the theorem proves
Lemma~\ref{absorb} in all three cases.

The analytic input is the restricted spectral gap theorem of Boutonnet,
Ioana and Salehi Golsefidy \cite[Theorem~6.7]{BISG}. It bounds the
norm of a convolution operator outside a finite-dimensional subspace.
Two points require care. First, the theorem requires quantitative escape
of a random walk from neighbourhoods of proper subgroups. We construct
the step distribution explicitly, following the clustering argument of
\cite[\S3.3]{BISG}, to retain control of its support size. Second,
the exceptional subspace depends on the step distribution. We fix the
distribution first, then smooth a singular probability. The square roots
of the smoothed densities converge weakly to zero, which removes the
entire finite-dimensional obstruction.

\subsection{Escape from proper connected subgroups}

Let $J$ denote $\mathrm{SO}(3)$ or $\mathrm{SO}^{0}(2,1)$.
Both are connected simple Lie groups with trivial centre.
In either case $\|g-h\|_{\mathrm{HS}}$ is an adjoint metric as in
\cite[\S2.5]{BISG}. Indeed the Lie algebra is equivariantly
isomorphic to $\bigwedge^2\mathbb R^3$ using the invariant quadratic
form, and this is isomorphic to $\mathbb R^3$ using the volume form
and the same quadratic form. Choose the corresponding basis.
Write $H^{(\delta)}$ for the union of the closed $\delta$-balls
centred in $H$.

\begin{lemma}[Escape estimate]\label{lem:gap-escape}
There exist $d_1,d_2>0$ such that for every sufficiently small
$\varepsilon>0$ there is a symmetric set $T\subseteq J$ of
$2\lceil\varepsilon^{-1/10}\rceil$ elements, all at distance less
than $\varepsilon$ from $I$, whose uniform probability $\mu$ satisfies
\begin{equation}\label{eq:gap-escape}
 \mu^{*2n}(H^{(\delta)})\le\delta^{d_1},
 \qquad n=\left\lfloor
 d_2\frac{\log(1/\delta)}{\log(1/\varepsilon)}\right\rfloor
\end{equation}
for all sufficiently small $\delta>0$ and every proper connected
closed subgroup $H<J$. In the noncompact case we can require in addition
that the lifts of elements of $T$ near $I$ under
$\mathrm{SL}_2(\mathbb R)\longrightarrow
\mathrm{PSL}_2(\mathbb R)\simeq\mathrm{SO}^{0}(2,1)$ have
Hilbert--Schmidt distance less than $\varepsilon$ from $I$.
\end{lemma}

\begin{proof}
There are two scales in \eqref{eq:gap-escape}. We must first choose
$d_1,d_2$ independently of $\varepsilon$. Once $\varepsilon$ and the
generators are fixed, the threshold for $\delta$ may depend on them.
We construct a free family in the $\varepsilon$-ball for which a
word of length $n$ in the new generators has length
$O(n\log(1/\varepsilon))$ in a fixed pair of algebraic generators. This
will turn proximity to a subgroup into an exact relation.

\smallskip\noindent\emph{Two free generators.}
Write $\sigma=-1$ for the compact case and $\sigma=1$ for the other
case, with invariant form $-\sigma x_0^2+x_1^2+x_2^2$.
Choose a fixed large integer $b$ divisible by $3$.
For $i=1,2$ let $A_i$ act on coordinates $(0,i)$ by
\[
 \frac1b\begin{pmatrix}
 b+\sigma&\sigma\sqrt{2b+\sigma}\\
 \sqrt{2b+\sigma}&b+\sigma
 \end{pmatrix}
\]
and fix the remaining coordinate. The identity
$(b+\sigma)^2-\sigma(2b+\sigma)=b^2$ gives determinant one and
preservation of the form. In the noncompact case the upper left
entry is positive, so the time orientation is preserved. Take $b$
large enough that the operator norms of $A_i^{\pm1}$ are
at most $\exp(10^{-4})$, which is possible since they tend to $I$.

We verify that these two matrices generate a free group. Reduce $bA_i^{\pm1}$
over the ring of integers of $\mathbb Q(\sqrt{2b+\sigma})$
modulo a prime above $3$.
Each reduction has rank one, with $(0,0)$ entry $\sigma$ and support
inside its coordinate plane. Two consecutive factors with distinct
indices have product with nonzero $(0,0)$ entry. Two identical factors
also have nonzero product, since the square of this rank-one matrix is
$2\sigma$ times the matrix. A product of rank-one matrices is nonzero
whenever every adjacent product is nonzero, as follows by writing each
as a column times a row. Thus a nonempty reduced word of length $r$,
after multiplication by $b^r$, has nonzero reduction, whereas $b^r I$
has zero reduction.

There is a constant $C_0$ such that for every word $g\ne I$ of
length at most $r\ge1$ in these letters and their inverses,
\begin{equation}\label{eq:gap-height}
 \|g-I\|_{\mathrm{HS}}\ge \exp(-C_0 r).
\end{equation}
In fact a nonzero entry of $b^r(g-I)$ is an algebraic integer whose
conjugates have absolute values bounded by $\exp(O(r))$. Its field norm
is a nonzero integer, giving \eqref{eq:gap-height}.

\smallskip\noindent\emph{A free family near the identity.}
Put $L=\lceil100\log(1/\varepsilon)\rceil$. The cubes $w^3$ of the $2^L$ positive words $w$ of length $L$
freely generate a group. Indeed consider a reduced product of cubes
and their inverses. At a junction of opposite signs fewer than $L$
letters cancel, since cancellation of $L$ letters would identify the
underlying positive words. At a junction of equal signs none cancel.
The maximal cancellations at the original junctions are disjoint,
leaving the middle copy of each word untouched. After these cancellations
the surviving letters at each junction do not cancel.

All these matrices and their inverses have operator norm at most
$R=\exp(3\cdot10^{-4}L)$. Partition the box $[-R,R]^9$ into boxes
of side at most $a\varepsilon/R$ for a fixed small $a>0$.
The number of boxes needed is at most
\[
 (1+2R^2/(a\varepsilon))^9\le \exp(0.1 L)
\]
for all large $L$, since $9(0.0006+0.01)<0.1$.
One box contains at least $\exp(0.5 L)$ of the cubes.
Choose one, $u_0$, in this box. For each other cube $u$ there,
$\|u_0^{-1}u-I\|_{\mathrm{HS}}\le3a\varepsilon$,
and the same bound holds for its inverse.
The new generators $u_0^{-1}u$ freely generate, by the free basis
change fixing $u_0$ and multiplying each other generator on the left
by $u_0^{-1}$. Take $M=\lceil\varepsilon^{-1/10}\rceil$ of them
and let $T$ consist of these generators and their inverses.
Take $3a<1$. In the noncompact case further decrease $a$, if needed,
using smoothness of the local inverse of the double covering at $I$.
This gives the lift bound. Each element of $T$ has word length at most
$6L$ in $A_1,A_2$.

\smallskip\noindent\emph{Short words close to a subgroup.}
Fix a proper connected closed subgroup $H$ of $J$. As $J$ is
three-dimensional and connected, $H$ has dimension at most two and is
metabelian. Indeed its derived Lie algebra has dimension
at most one, and the connected subgroup generated by the exponentials
of this algebra is abelian and contains the commutator subgroup. Thus
with $[x,y]=xyx^{-1}y^{-1}$, the word
\[
 W(x,y)=[[x,y],x[x,y]x^{-1}]
\]
is identically $I$ on $H\times H$.

If $x,y\in H^{(\delta)}$ each have $T$-length at most $2n$, then
\begin{equation}\label{eq:gap-word}
 \|W(x,y)-I\|_{\mathrm{HS}}\le \delta\exp(C_1 nL)
\end{equation}
for a fixed $C_1$ and $n\ge1$, $\delta<1$.
Indeed $x,y$ have operator norms at most $R^{4n}$ by their
$A_i$-length bound $12nL$. The same exponential bound up to a factor
of two applies to approximants in $H$. Inversion in $J$ is transpose
conjugated by the diagonal form matrix, so the inverse approximants
have the same error. Telescoping the fixed product defining $W$ proves
\eqref{eq:gap-word}. If $W(x,y)\ne I$, its distance from $I$ is at
least $\exp(-C_2 nL)$ by \eqref{eq:gap-height}.
Take $d_2>0$ so small that $101(C_1+C_2)d_2<1$. For $n$ as in
\eqref{eq:gap-escape}, $L\le101\log(1/\varepsilon)$ gives
\[
  (C_1+C_2)nL \le 101(C_1+C_2)d_2\log(1/\delta)<\log(1/\delta).
\]
Thus the upper bound in \eqref{eq:gap-word} is strictly smaller than
the lower bound for a nonidentity word. We conclude that $W(x,y)=I$.

We now use freeness to show that $W(x,y)=I$ implies $[x,y]=I$. In fact, if
$z=[x,y]\ne I$, the commuting nonidentity elements $z$ and
$xzx^{-1}$ have the same translation axis in the Cayley tree.
Hence $x$ preserves the axis of $z$. Its stabilizer acts by
translations, since the free action has neither fixed vertices
nor edge inversions. This stabilizer is cyclic, and $x$ commutes
with $z$. Now $yxy^{-1}=z^{-1}x$ is a nonidentity element preserving
the same axis, so $y$ also preserves it. This contradicts
$z\ne I$. Consequently all elements of $T$-length at most $2n$
in $H^{(\delta)}$ commute pairwise. They lie in one cyclic group
if any is nonidentity, so there are at most $4n+1$ such elements.
Here the length of the $k$th power of a nontrivial word is at least
$|k|$, by cyclic reduction.

\smallskip\noindent\emph{The random walk.}
Every atom of the $2n$-step simple random walk
on the free group of rank $M$ has mass at most
$(\sqrt{2M-1}/M)^{2n}$. Orient its Cayley tree towards any fixed end,
so each vertex has one parent and $2M-1$ children. The operator
sending a function to its value at the parent has norm
$\sqrt{2M-1}$ on $\ell^2$. Its sum with its adjoint is the adjacency
operator. Divide by $2M$ and take the $2n$th power to get the bound.
Thus for small $\varepsilon$ the mass in question is at most
\[
 (4n+1)(2/M)^n\le (4n+1)\varepsilon^{n/20}
 \le \delta^{d_2/80}
\]
for all sufficiently small $\delta$ at fixed $\varepsilon$.
Indeed $n\ge(d_2/2)\log(1/\delta)/\log(1/\varepsilon)$ eventually,
so $\varepsilon^{n/20}\le\delta^{d_2/40}$. For fixed $\varepsilon$
the factor $4n+1$ is $O_\varepsilon(\log(1/\delta))$ and is absorbed
by $\delta^{-d_2/80}$ for all sufficiently small $\delta$. This proves
the lemma with $d_1=d_2/80$.
\end{proof}

\subsection{From escape to displacement}
Write $\mu$ for the uniform probability on $T$ from
Lemma~\ref{lem:gap-escape}. We first obtain the required lower bound
on the group itself. This is the only place where we use the restricted
spectral gap theorem.

\begin{lemma}[Displacement on the group]\label{groupgap}
Fix a compact set $D\subseteq J$. For small
$\varepsilon$, the set $T$ from Lemma~\ref{lem:gap-escape} satisfies
\begin{equation}\label{eq:gap-on-group}
 \max_{t\in T}\|t_*\lambda-\lambda\|_{\mathrm{TV}}\ge 1
\end{equation}
for every Haar-singular probability $\lambda$ supported on $D$,
where $t$ acts by left translation.
\end{lemma}

\begin{proof}
Choose a compact neighbourhood $B$ of $D$.
By \cite[Theorem~6.7]{BISG}, applied to $J,B,d_1,d_2$
and \eqref{eq:gap-escape}, there is a $c>0$ and, for each
sufficiently small $\varepsilon$, a finite-dimensional subspace
$V\subseteq L^2(B)$ such that
\[
 \|\mu*f\|_{L^2(J)}\le \varepsilon^c \|f\|_{L^2(J)}
 \qquad(f\in L^2(B)\ominus V).
\]
Here functions on $B$ are extended by zero. Fix such $\varepsilon$
with $\varepsilon^c\le1/2$.

Following the square-root smoothing argument in
\cite[Proposition~5.1]{Slutsky}, let $h_j$ be the densities of
$\lambda*\rho_j$ for an approximate identity of nonnegative
probability densities supported in shrinking neighbourhoods of $I$.
The functions $f_j=\sqrt{h_j}$ have norm one in $L^2(J)$ and
eventually vanish off $B$. Moreover, $f_j\rightharpoonup0$.
Indeed for any $v\in L^2(J)$ and $\eta>0$ choose a compact Haar-null
set $E$ with $\lambda(E)>1-\eta$ and an open neighbourhood $U$ of
$E$ with $\|1_U v\|_2<\eta$. For large $j$ we have
$E\operatorname{supp}\rho_j\subseteq U$, so
$|\langle f_j,v\rangle|\le\eta+\sqrt\eta\|v\|_2$.
Since $\eta$ is arbitrary, this proves the weak convergence.

Let $P_V$ denote the orthogonal projection onto the fixed space $V$.
Finite dimensionality gives $\|P_Vf_j\|_2\to0$. Applying the
restricted estimate to $f_j-P_Vf_j$ and the contraction bound to
$P_Vf_j$ gives
\[
 \|\mu*f_j\|_2\le \tfrac12\|f_j-P_Vf_j\|_2+\|P_Vf_j\|_2
               \le \tfrac12+o(1).
\]
For each $t\in T$ the square-root inequality and contraction under
right convolution give
\[
 \|f_j(t^{-1}\cdot)-f_j\|_2^2
 \le \|h_j(t^{-1}\cdot)-h_j\|_1
 \le \|t_*\lambda-\lambda\|_{\mathrm{TV}} .
\]
Averaging the left side gives
$2-2\langle\mu*f_j,f_j\rangle$, whose lower limit is at least one.
This proves \eqref{eq:gap-on-group}.
\end{proof}

\subsection{Passing to the three spaces}
A compact stabilizer lets us lift a measure equivariantly by averaging
on each fibre. The punctured plane has a noncompact stabilizer. There
we average on a bounded interval in the fibre and estimate the loss
of equivariance.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
For $S^2$ and $\mathbb H^2$, write $X=J/P$ with $P$ a compact
point stabilizer. Lift $\nu$ to $J$ by putting Haar probability on
each fibre. This operation is equivariant and contracts total
variation. The lift is supported on the compact inverse image of $K$
and is Haar-singular by the quotient integral formula. Thus
\eqref{eq:gap-on-group} applies with $S=T$.

For the punctured plane, project by $p:v\mapsto\{v,-v\}$ onto
$Z=(\mathbb R^2\setminus\{0\})/\{\pm1\}$. The group
$J\simeq\mathrm{PSL}_2(\mathbb R)$ acts transitively on $Z$ with
stabilizer at $p((1,0))$ equal to the image of
\[
 u(r)=\begin{pmatrix}1&r\\0&1\end{pmatrix},
 \qquad r\in\mathbb R .
\]
Write $u(r)$ also for its class. The projected probability
$\bar\nu=p_*\nu$ is singular for the invariant area on $Z$, since
the inverse image of the projection of a null set is contained in
the union of that set and its negative.

Let $a(p(v))$ be the class of the matrix with columns $v$ and
$v^\perp/|v|^2$, where $v^\perp=(-v_2,v_1)$.
This gives a smooth section of $J\to Z$. Write
\[
 t a(z)=a(tz)u(\beta(t,z)).
\]
Since $\beta$ is continuous and $\beta(I,z)=0$,
$|\beta(t,z)|\le1/2$ for all $z\in p(K)$ and all $t$ sufficiently
close to $I$. Lift probabilities on $Z$ by replacing $z$ with the
distribution of $a(z)u(r)$ for $r$ uniform on $[-1,1]$. Denote this
operation by $L$. The lift $L\bar\nu$ is supported on the fixed
compact set $D=a(p(K))u([-1,1])$, and is Haar-singular since Haar
measure disintegrates over $Z$ with Lebesgue measure along the
$u(r)$ fibres. For $t$ sufficiently close to $I$,
\[
 \|t_*L\bar\nu-L\bar\nu\|_{\mathrm{TV}}
 \le 1/2+\|t_*\bar\nu-\bar\nu\|_{\mathrm{TV}} .
\]
Indeed translating the uniform interval by $\beta$ costs at most
$|\beta|$ in total variation, and $L$ contracts total variation.

The compact set $D$ is independent of $\varepsilon$. Apply
Lemma~\ref{groupgap} on $D$, taking $\varepsilon$ small enough for
the interval estimate as well. Choose the lifts $S$ of $T$ near $I$
as in Lemma~\ref{lem:gap-escape}. They form a symmetric set by local
uniqueness. Since $p$ intertwines the actions and pushforward contracts
total variation, we obtain
\[
 1\le\max_{t\in T}\|t_*L\bar\nu-L\bar\nu\|_{\TV}
   \le\tfrac12+\max_{s\in S}\|s_*\nu-\nu\|_{\TV}.
\]
This gives \eqref{eq:gap-singular} in all cases. The cardinality bound
follows from $2\lceil\varepsilon^{-1/10}\rceil\le4\varepsilon^{-1/10}$.
The point displacement estimate follows from smoothness of each
action on compact sets.
\end{proof}

\Needspace{7\baselineskip}
\section{The torus for the affine plane}\label{sec:torus}

In case~\textup{(iii)} the linear parts lie in the discrete group
$\SL_2(\Z)$, so every sufficiently small motion is a translation.
We use a single action on the torus at every scale. When we return
to a square of side $h$, only the translation part of each branch
changes with $h$.

Fix an irrational $\alpha$ and let
$\Gamma=\Z^2\rtimes\SL_2(\Z)$ act on $\T^2=\R^2/\Z^2$ by
\[
 (v,A)x=Ax+\alpha v\pmod{\Z^2}.
\]
Let $S$ be the symmetric generating set consisting of the two standard
translations by $\alpha e_i$, the two elementary upper and lower
unipotent matrices with off-diagonal entry one, and their inverses.
Use normalized Haar measure on the torus.

\begin{lemma}[Displacement on the torus]\label{torus}
There exists $\eta>0$ for which \eqref{sing} holds for $S$ on the
whole torus.
\end{lemma}

\begin{proof}
We include the relative property~(T) argument for
$(\Gamma,\Z^2)$ (cf.\ \cite{BHV}).
Suppose there are singular probabilities $\nu_j$ whose maximum
displacements tend to zero. Let $\lambda_j$ be a convex combination
of all the translates of $\nu_j$ by $\Gamma$ with strictly positive
weights. Countability makes $\lambda_j$ singular, and positivity of every
weight makes it quasi-invariant. On $L^2(\lambda_j)$ take the unitary representation
\[
 (\pi_j(g)f)(x)=
 \sqrt{\frac{d(g_*\lambda_j)}{d\lambda_j}(x)}\,f(g^{-1}x).
\]
The unit vectors $\xi_j=\sqrt{d\nu_j/d\lambda_j}$ satisfy
$\|\pi_j(g)\xi_j-\xi_j\|_2^2\le\|g_*\nu_j-\nu_j\|_{\TV}$, so they
are almost invariant under every fixed group element. Yet $\pi_j$
has no $\Z^2$-fixed unit vector $f$. Otherwise $|f|^2\lambda_j$ is
invariant under a dense subgroup of translations, hence under all
translations by testing on continuous functions. This contradicts
singularity.

It remains to see why almost invariant vectors force an invariant
vector for the translation subgroup in some $\pi_j$. Let $\omega_j$
be the spectral probability of $\xi_j$ for the two commuting translation unitaries
on the dual torus. It has no mass at zero because the spectral
projection there is the projection onto the fixed space. Also
\[
 \int_{\T^2}\sum_{i=1}^2|e^{2\pi i x_i}-1|^2\,d\omega_j(x)
       =\sum_{i=1}^2\|\pi_j(e_i,I)\xi_j-\xi_j\|_2^2\longrightarrow0.
\]
Thus it concentrates in every neighbourhood of zero. The spectral
probability of $\pi_j(0,A)\xi_j$ is $(A^{-T})_*\omega_j$ by
conjugation on $\Z^2$. It differs from $\omega_j$ in total variation
by at most $2\|\pi_j(0,A)\xi_j-\xi_j\|_2$, by testing the spectral
calculus against functions bounded by one.

Map a nonzero point of the dual torus to the line spanned by its
representative in $[-1/2,1/2)^2$. For each fixed $A^{-T}$ this map
is equivariant on a sufficiently small punctured neighbourhood of
zero, where applying $A^{-T}$ entails no reduction modulo $\Z^2$.
For each fixed $A$ the mass outside this neighbourhood tends to zero.
Together with the total variation estimate this implies that any weak
subsequential limit of the projected probabilities on the compact
projective line is $\SL_2(\Z)$-invariant. Each elementary
unipotent forces such a probability to be a point mass at its fixed
line, since on the complement it acts as a translation of the real
line by one. Their fixed lines are distinct, a contradiction.
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of Lemma~\ref{absorb} for the affine plane]
Apply Lemmas~\ref{torus} and \ref{compress} on the torus with
$D=K=\T^2$. This fixes $C$ independently of the scale and allows
any $k$. Choose $h>0$ so small that $C$ disjoint translates of
$Q=[0,h)^2$ fit in $U$. Cover $P$ by finitely many translates
of $Q$, then choose $k$ with $2^k C$ at least the number of translates.

Identify $\T^2$ with $Q$ by multiplying its half-open representatives
by $h$. Each generator on $Q$ acts piecewise by
\[
              x\longmapsto Ax+h\alpha v-hn,\qquad n\in\Z^2,
\]
where $n$ is chosen to land in $Q$. There are finitely many $n$
since $Q$ is bounded. For each possible $n$, the corresponding region
is Borel and the map has linear part $A\in\SL_2(\Z)$, as required.

Include in $F$ all these branch motions and all covering and packing
translations and their inverses. Then for any $F$-invariant Borel
null $Y$, the pullback of $Y\cap Q$ is Haar-null and invariant under
$S$, since all branches preserve membership in $Y$ and $S$ is symmetric.
Send $P\cap Y$ into labelled copies of $Q\cap Y$ as above, compress
on the torus, and place the $C$ remaining copies in $U\cap Y$.
Each word has length at most $kC$ and every letter has a fixed finite
list of branches. We may therefore include all possible composites in
$F$ before choosing $Y$. This proves the assertion for the affine plane.
\end{proof}

This proves the last case of Lemma~\ref{absorb} and completes
the proofs of Theorems~\ref{main} and~\ref{uniform}.

\section{The Euclidean proof in Lean}\label{sec:lean}

The formalization proves both assertions of Theorem~\ref{euclidean}
and the Euclidean cases of Theorems~\ref{main} and~\ref{uniform}.
The links below point to the four theorems in the namespace
\texttt{EuclideanEquidecomposition} at a fixed revision.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{euclidean}, existence & \leandecl{64}{borel\_equidecomposition}\\
Theorem~\ref{euclidean}, fixed radii & \leandecl{75}{common\_motions}\\
Theorem~\ref{main}, action (i) & \leandecl{85}{classification}\\
Theorem~\ref{uniform}, action (i) & \leandecl{95}{uniform\_motions}\\
\bottomrule
\end{tabular}
\end{center}
\noindent
In the \href{\proofsrc/Solution.lean\#L18}{definitions}, a motion
is an affine isometry with determinant one on its linear part. A
partition is indexed by the finite set of allowed motions. Its
pieces and their images form disjoint unions equal to the two sets
pointwise. Allowing empty pieces permits one list to serve many pairs.
In both uniform statements the existential quantifier on that list
precedes the universal quantifiers on $A$ and $B$. The
\href{\proofsrc/BorelEquidecomposition/Explicit.lean\#L49}{expanded
three-dimensional statement} deletes unused motions and numbers the
nonempty pieces.

\subsection{How the analytic inputs are proved}
The formal proof derives both the conull matching and the displacement
bound. It starts in dimension three. The
\href{\proofsrc/SPECTRAL-GAP.md}{spherical gap argument} constructs a
finite family of rotations working on every nonconstant polynomial
layer in $L^2(\mathbb S^2)$. The uniformity in the degree is the
essential point. Here is how it enters the argument.

On the layer of degree $n+1$ and dimension $m\ge n+1$, let $r$ be
the dimension of the spectral subspace for $[0.99,1]$ of the
average of six fixed rotations, taken in inverse pairs. The
\href{\proofsrc/BorelEquidecomposition/TraceRank.lean\#L110}{trace estimate}
gives $r^4\le C(n+1)$ with $C$ independent of $n$. For an additional
Haar rotation, the expected squared Hilbert--Schmidt norm of its
compression to this subspace is $r^2/m$, by orthogonality of matrix
coefficients. If a unit vector is moved by at most $1/100$ by each of the six
rotations and the new one, its projection onto the subspace retains
at least $0.99$ of its squared norm. Replacing both vectors in its
correlation with the new rotation by the projected vectors costs at
most $2/10$. The projected correlation exceeds $1/2$, forcing the
squared Hilbert--Schmidt norm to exceed $1/4$. This event depends
only on the rotation and the subspace, so it tests all unit vectors
at once. The probability that
four independent rotations all pass that threshold is therefore at most
\[
              (4r^2/m)^4\le 4^4 C^2/(n+1)^2 .
\]
This is summable. Almost surely the same four choices exclude almost
invariance on every sufficiently high layer. Compactness of the unit
sphere in each of the remaining layers supplies finitely many more
rotations. The \href{\proofsrc/BorelEquidecomposition/SpectralGap.lean\#L17}{resulting
gap} gives both inputs in dimension three.

\subsection{Why expansion and displacement ascend separately}
The induction from $d$ to $d+1$ illustrates a difference between
volume and singular probabilities. For
\href{\proofsrc/BorelEquidecomposition/CubeExpansion.lean\#L14}{expansion},
take $P=[-1,1]^{d+1}$, put $M=|P|$ and let $E\subseteq P$ be Borel.
Use lower-dimensional motions on the last $d$ coordinates and adjoin
the identity and a quarter turn $g$ in the first two coordinates.
Write $\delta$ for the increase in volume inside $P$ under the union
of these images of $E$. Rounding each fibre to the nearer of the empty
and full fibres gives a cylinder $C$ with $|E\triangle C|\le4\delta$
by \href{\proofsrc/BorelEquidecomposition/FiberExpansion.lean}{fibre expansion}.
The events $C$ and $g^{-1}C$ depend on different coordinates under
normalized volume on $P$. Thus
\[
 \frac{|C|(M-|C|)}{M}=|C\setminus g^{-1}C|
 \le 2|E\triangle C|+|gE\setminus E|\le9\delta .
\]
Since $t\mapsto t(M-t)$ is $M$-Lipschitz on $[0,M]$, we obtain
$|E|(M-|E|)\le13M\delta$. This bound is uniform in $E$.

For \href{\proofsrc/BorelEquidecomposition/ProductGap.lean\#L118}{displacement},
a set of exceptional fibres of Lebesgue measure zero can carry the
entire singular probability. Saturate a null carrier under the lifted
motions. Fubini gives null sections away from a null set of first
coordinates. If the regular part carries at least half the probability,
use it. Otherwise a quarter turn puts the exceptional cylinder inside
a set with null sections at \emph{every} height. Saturating these
sections under the lower-dimensional motions preserves nullity.
In the selected coordinate system, take a compact subset losing
arbitrarily little of the retained mass. Strict divergence on a compact
section persists for nearby sections. A finite choice of witnesses,
depending only on the fixed coordinate, therefore suffices.
The \href{\proofsrc/BorelEquidecomposition/ProductGapIntegral.lean}{integrated
estimate} bounds the error from the discarded mass.

\subsection{How the conull matching is obtained}
Section~\ref{sec:match} uses the matching theorem of Lyons and
Nazarov \cite{LN} in the form of \cite{GMP}. The formal proof constructs the matching from
\eqref{eq:neighbours}. The issue is convergence. Rerouting along
longer and longer paths can change the partner of a point infinitely
often, even if the unmatched mass tends to zero.

Write $a=m(A)$ and let $u$ be the unmatched source mass. From the
unmatched sources, move forward along all allowed edges and backwards
along matched edges. If the first $2k$ target layers miss the unmatched
targets up to measure zero, \href{\proofsrc/BorelEquidecomposition/MatchGrowth.lean\#L66}{alternating
growth} gives $2^k u\le a$. Expansion first increases the reached set
and then, once it occupies more than half a side, decreases the
unreached complement. If the first positive intersection occurs at
layer $n+1$, one can gain mass $\delta>0$ by
\href{\proofsrc/BorelEquidecomposition/Augment.lean\#L52}{rerouting}
on source mass at most $(n+1)\delta$.

Put $k=\lfloor n/2\rfloor$. Since $n+1\le 2(k+1)\le 4\cdot 2^{k/2}$ and
$2^ku\le a$, the cost satisfies
\[
 (n+1)\delta\le 4\sqrt{a/u}\,\delta
      \le 8\sqrt a\big(\sqrt u-\sqrt{u-\delta}\big).
\]
For the numerical bound, $k+1\le 2\cdot
2^{k/2}$ holds for $k=0,1,2$ and follows by induction thereafter
since $(k+2)/(k+1)\le4/3<\sqrt 2$ for $k\ge2$. The formal proof uses the weaker constant $100$ in place of $8$.

We compare matchings whose domains increase up to null sets and
charge each edit to the drop in $100\sqrt{au}$. These drops telescope.
The union of all later edit sets has measure tending to zero with
the starting stage. Thus almost every source changes partner only
finitely often. The \href{\proofsrc/BorelEquidecomposition/MatchLimit.lean\#L129}{eventual
matching} is Borel off a Borel null set. To ensure that the limiting loss vanishes, at
stage $j$ choose a matching within $2^{-j}$ of the infimum of the
losses attainable from the present matching under this cost bound.
The bound passes to the limit and is transitive by the triangle
inequality for the measure of disagreement. A further improvement
of the limit would therefore have been attainable at every earlier
stage, contradicting these choices. The
\href{\proofsrc/BorelEquidecomposition/MatchEnd.lean\#L61}{minimality
argument} now rules out positive loss.

\subsection{From labels to pieces}
The code uses a finite cover by overlapping balls in the folding
argument of Section~\ref{sec:grid}. Assign a point to the first ball
containing it. Once that index is retained alongside the flow label,
the inverse motion recovers the point. This implements exactly the
information retained by the half-open cube index in the written proof.
The following links locate the steps where the type of object changes.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Output of the formal construction\\
\midrule
\href{\proofsrc/BorelEquidecomposition/Threshold.lean\#L554}{Lemma~\ref{local}}
 & A bounded field with pointwise divergence\\
\href{\proofsrc/BorelEquidecomposition/Compression.lean\#L389}{Lemma~\ref{compress}}
 & An injection on labelled copies with controlled length\\
\href{\proofsrc/BorelEquidecomposition/Folding.lean\#L205}{Lemma~\ref{fold}}
 & A fixed output multiplicity\\
\href{\proofsrc/BorelEquidecomposition/Absorption.lean\#L57}{Lemma~\ref{absorb}}
 & An injection into a prescribed open set\\
\href{\proofsrc/BorelEquidecomposition/Repair.lean\#L123}{Proposition~\ref{repair}}
 & An exact partition with Borel pieces\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Scope of verification}
At \href{\proofsrc/verify.sh}{revision \texttt{9bc2024af36f}}, the project
uses Lean~4.35.0 and Mathlib revision
\texttt{56a005855ea1}. Its \href{\proofsrc/VERIFICATION.md}{verification
guide} records kernel replay of the library, the axiom audit and the
Nanoda check of exported dependencies. The allowed axioms are
propositional extensionality, classical choice and quotient soundness.
The
\href{\proofsrc/BorelEquidecomposition/Matching.lean\#L21}{matching
theorem} is included in the checked library. The applications to actions
(ii)--(v) in Sections~\ref{sec:packing}--\ref{sec:torus} are written
arguments outside the formalized claims.

To reproduce the library checks from the project root, run
\texttt{lake exe cache get} followed by \texttt{bash verify.sh}.
To check the public statements and their dependencies, run
\texttt{lake build Solution} followed by
\href{\proofsrc/verification/Compared.lean}{\texttt{lake env lean verification/Compared.lean}}.
The separate file \texttt{Challenge.lean} specifies the targets.
The proof imports the library directly.

\Needspace{9\baselineskip}
\section*{Contributions and provenance}
Wentao Li initiated the investigation. ChatGPT (OpenAI) developed the
arguments and drafted the manuscript. OpenAI coding agents formalized
the Euclidean results. Claude Code (Claude Opus 5.6) prepared the
standalone statements, their proofs from the library, and an additional
audit. OpenAI Codex helped revise this edition. The December 25 draft
treated Euclidean space. The December 26 revision extended the
argument to five actions.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{4pt}
\raggedright
\bibitem{BBW}
A. Bernshteyn, M. Bowen and F. Weilacher.
Measurable matchings in unbalanced graphs.
Preprint (2026).
\href{https://arxiv.org/pdf/2606.11558v2}{arXiv:2606.11558v2}.

\bibitem{BHV}
B. Bekka, P. de la Harpe and A. Valette.
\emph{Kazhdan's Property (T)}. New Mathematical Monographs 11,
Cambridge University Press, 2008.
\href{https://doi.org/10.1017/CBO9780511542749}{doi:10.1017/CBO9780511542749}.

\bibitem{BISG}
R. Boutonnet, A. Ioana and A. Salehi Golsefidy.
Local spectral gap in simple Lie groups and applications.
\emph{Invent. Math.} \textbf{208} (2017), 715--802.
\href{https://doi.org/10.1007/s00222-016-0699-8}{doi:10.1007/s00222-016-0699-8}.
Numbering from \href{https://arxiv.org/pdf/1503.06473v3}{arXiv:1503.06473v3}.

\bibitem{Dri}
V. G. Drinfeld. Finitely-additive measures on $S^2$ and $S^3$,
invariant with respect to rotations.
\emph{Funct. Anal. Appl.} \textbf{18} (1984), 245--246.
\href{https://doi.org/10.1007/BF01086166}{doi:10.1007/BF01086166}.

\bibitem{GMP}
{\L}. Grabowski, A. M\'ath\'e and O. Pikhurko.
Measurable equidecompositions for group actions with an expansion property.
\emph{J. Eur. Math. Soc.} \textbf{24} (2022), 4277--4326.
\href{https://doi.org/10.4171/JEMS/1189}{doi:10.4171/JEMS/1189}.
See \href{https://arxiv.org/pdf/1601.02958v6}{arXiv:1601.02958v6},
Example~1.9 and \S9, pp.~7 and 51.

\bibitem{GMPCircle}
{\L}. Grabowski, A. M\'ath\'e and O. Pikhurko.
Measurable circle squaring.
\emph{Ann. of Math.} (2) \textbf{185} (2017), 671--710.
\href{https://doi.org/10.4007/annals.2017.185.2.6}{doi:10.4007/annals.2017.185.2.6}.
\href{https://arxiv.org/abs/1501.06122}{arXiv:1501.06122}.

\bibitem{Koide}
A. Koide. A counterexample to Gardner's measurable equidecomposition conjecture.
\href{https://hexagonmath.org/abs/2612.08984v1}{Hexagon 2612.08984v1} (2026).

\bibitem{Lac}
M. Laczkovich. Equidecomposability of Jordan domains under groups of isometries.
\emph{Fund. Math.} \textbf{177} (2003), 151--173.
\href{https://doi.org/10.4064/fm177-2-4}{doi:10.4064/fm177-2-4}.

\bibitem{LN}
R. Lyons and F. Nazarov. Perfect matchings as IID factors on
non-amenable groups. \emph{European J. Combin.} \textbf{32}
(2011), 1115--1125.
\href{https://doi.org/10.1016/j.ejc.2011.03.008}{doi:10.1016/j.ejc.2011.03.008}.
\href{https://arxiv.org/pdf/0911.0092v3}{arXiv:0911.0092v3}, Remark~2.6.

\bibitem{Mar}
G. A. Margulis. Some remarks on invariant means.
\emph{Monatsh. Math.} \textbf{90} (1980), 233--235.
\href{https://doi.org/10.1007/BF01295368}{doi:10.1007/BF01295368}.

\bibitem{Marks}
A. S. Marks.
Measurable graph combinatorics.
\emph{Proc. Int. Congr. Math. 2022}, vol.~3, EMS Press, 2023, 1488--1502.
\href{https://doi.org/10.4171/ICM2022/157}{doi:10.4171/ICM2022/157}.
See \href{https://math.berkeley.edu/~marks/papers/measurable_graph_comb.pdf}{author's version}, p.~10.

\bibitem{MU}
A. S. Marks and S. T. Unger. Borel circle squaring.
\emph{Ann. of Math.} (2) \textbf{186} (2017), 581--605.
\href{https://doi.org/10.4007/annals.2017.186.2.4}{doi:10.4007/annals.2017.186.2.4}.
See also \href{https://arxiv.org/pdf/1612.05833v2}{arXiv:1612.05833v2}, Theorem~1.2.

\bibitem{Slutsky}
K. Slutsky. The Borel Ruziewicz problem.
Preprint, 18 November 2026.
\href{https://arxiv.org/pdf/2611.24066v1}{arXiv:2611.24066v1}.
See also \href{https://hexagonmath.org/abs/2611.00309}{Hexagon 2611.00309},
12 November 2026. Numbering follows the arXiv version.

\bibitem{Sul}
D. Sullivan. For $n>3$ there is only one finitely additive rotationally
invariant measure on the $n$-sphere defined on all Lebesgue measurable
subsets. \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{4} (1981), 121--123.
\href{https://doi.org/10.1090/S0273-0979-1981-14880-1}{doi:10.1090/S0273-0979-1981-14880-1}.

\end{thebibliography}
\end{document}